\documentclass[11pt]{amsart}
\usepackage[margin=2.6cm]{geometry}
\usepackage{amssymb,booktabs,hyperref}
\newtheorem{theorem}{Theorem}\newtheorem{lemma}[theorem]{Lemma}\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newcommand{\ess}{\operatorname{ess}}
\title{A certified upper bound for the essential minimum of the Zhang--Zagier height}
\author{David Niedbala Giraudin}
\address{Independent researcher, France}
\urladdr{https://orcid.org/0009-0009-1526-1178}
\date{26 December 2026}
\begin{document}
\begin{abstract}
Let $h$ be the absolute logarithmic Weil height. We prove that the essential minimum of the Zhang--Zagier height $h(\alpha)+h(1-\alpha)$ satisfies
\[\ess\bigl(h(\alpha)+h(1-\alpha)\bigr)\le 0.2501414 .\]
The bound is obtained from an explicit probability measure on the two circles $|z|=1$ and $|z-1|=1$, shown to be a limit of Galois orbits of algebraic integers through the characterization of Burgos Gil, Menares, Qu and Sombra, together with a finite domination certificate involving six integer polynomials in $w=z(1-z)$. All global quantities are computed in ball arithmetic; the domination inequality on the circle is checked on $2^{21}$ intervals with an explicit rounding budget. Nothing in this note has been checked by a third party.
\end{abstract}
\maketitle

\section{Statement}
For $\alpha\in\overline{\mathbb Q}$ put $h_Z(\alpha)=h(\alpha)+h(1-\alpha)$ and let $C_{82}=\ess(h_Z)$ be the infimum of the $\theta$ such that $\{\alpha:h_Z(\alpha)\le\theta\}$ is infinite (constant 82a of the table of optimization constants maintained by Davis, Ivanisvili and Tao). Zagier \cite{Zag} showed that $h_Z\ge\frac12\log\frac{1+\sqrt5}2$ outside an explicit finite set; Doche \cite{Doc1,Doc2} gave $0.248247<C_{82}<0.254437$; Flammang \cite{Fla} improved the lower bound to $0.24874$, and the author \cite{NG} raised it to $0.2497815$. At the time of writing, the table records $0.24983265\le C_{82}\le 0.25185498$, and a preprint of A.~S.~Li \cite{Li} (version of 25 December 2026) announces $C_{82}<0.2502447$.

\begin{theorem}\label{main}
$C_{82}\le 0.25014135313981029 < 0.2501414$.
\end{theorem}

\section{The criterion}
Write $U_\mu(z)=\int\log|z-y|\,d\mu(y)$ for the logarithmic potential of a compactly supported probability measure $\mu$ on $\mathbb C$, and $g(z)=\log^+|z|+\log^+|1-z|$.

\begin{proposition}[Burgos Gil--Menares--Qu--Sombra {\cite[Thm.~4.1 and Prop.~6.4]{BGMQS}}; Smith \cite{Smi}, Orloski--Sardari \cite{OS}]\label{bgmqs}
Let $\mu$ be a compactly supported probability measure on $\mathbb C$, invariant under complex conjugation, such that $\int\log|P|\,d\mu\ge0$ for every nonzero $P\in\mathbb Z[x]$. Then $C_{82}\le\int g\,d\mu$.
\end{proposition}
Indeed, Theorem 4.1 of \cite{BGMQS} shows that such a $\mu$ is a limit of Galois orbit measures of distinct algebraic integers, and Proposition 6.4 applied to the Green function $g/2$ gives $\ess(h_{g/2})\le\int (g/2)\,d\mu$; for an algebraic integer $\alpha$ of degree $n$ with conjugates $\alpha_i$ one has $h_Z(\alpha)=\frac1n\sum_i g(\alpha_i)=2h_{g/2}(\alpha)$.

The infinitely many conditions $\int\log|P|\,d\mu\ge0$ are reduced to finitely many by the following lemma, which is the potential-domination constraint of the linear programme (11) of Orloski--Sardari \cite{OS} for the trace problem, transported to the present setting.

\begin{lemma}\label{dom}
Let $\mu$ be as above, $Q_1,\dots,Q_r\in\mathbb Z[x]$ nonconstant and $b_j\ge0$ with $\sum_j b_j\deg Q_j\le1$. Assume
\begin{enumerate}
\item $U_\mu(z)\ge\sum_j b_j\log|Q_j(z)|$ for all $z\in\mathbb C$;
\item $\int\log|f|\,d\mu\ge0$ for every irreducible factor $f$ of every $Q_j$.
\end{enumerate}
Then $\int\log|P|\,d\mu\ge0$ for every nonzero $P\in\mathbb Z[x]$.
\end{lemma}
\begin{proof}
By additivity it suffices to treat $P$ irreducible. If $P$ divides some $Q_j$ this is (2). Otherwise $P=a\prod_{i}(x-\alpha_i)$ is coprime to every $Q_j$, so $\operatorname{Res}(P,Q_j)=a^{\deg Q_j}\prod_iQ_j(\alpha_i)$ is a nonzero integer. By (1),
\begin{align*}\int\log|P|\,d\mu&=\log|a|+\sum_iU_\mu(\alpha_i)\ge\log|a|+\sum_jb_j\bigl(\log|\operatorname{Res}(P,Q_j)|-\deg Q_j\log|a|\bigr)\\&\ge\Bigl(1-\sum_jb_j\deg Q_j\Bigr)\log|a|\ge0.\qedhere\end{align*}
\end{proof}

\section{The certificate}
\subsection*{The measure}
Let $K=4096$, $J=K/2$, and let $F_J(\theta)=\sum_{|k|<J}(1-|k|/J)e^{ik\theta}$ be the Fej\'er kernel. The Jackson kernel $\mathcal J=F_J^2/\widehat{F_J^2}(0)$ is a nonnegative trigonometric polynomial of degree $<K$ with mean $1$. With $M_c=2048$ nodes $t_c=(c+\frac12)\pi/M_c$ and nonnegative masses $m_c$ of total mass $1$ (listed in the ancillary file; $1099$ are nonzero) put
\[\rho(\theta)=\sum_c m_c\,\tfrac12\bigl(\mathcal J(\theta-t_c)+\mathcal J(\theta+t_c)\bigr)=1+2\sum_{n=1}^{K-1}r_n\cos n\theta\ \ge0,\]
let $\mu_T$ be the measure $\rho(\theta)\,d\theta/2\pi$ on $|z|=1$, and let $\mu=\frac12(\mu_T+\sigma_*\mu_T)$ where $\sigma(z)=1-z$. Then $\mu$ is a probability measure on $\{|z|=1\}\cup\{|z-1|=1\}$, invariant under conjugation and under $\sigma$. Its potential is $U_\mu(z)=\frac12\bigl(U_T(z)+U_T(1-z)\bigr)$ with
\[U_T(x)=-\sum_{n<K}\frac{r_n}{n}\operatorname{Re}x^n\ (|x|\le1),\qquad U_T(x)=\log|x|-\sum_{n<K}\frac{r_n}{n}\operatorname{Re}x^{-n}\ (|x|\ge1).\]

\subsection*{The value}
Since $g$ is $\sigma$-invariant and $g(e^{i\theta})=\log^+|1-e^{i\theta}|$, integration by parts gives
\[\int g\,d\mu=\frac{\operatorname{Cl}_2(\pi/3)}{\pi}+2\sum_{n=1}^{K-1}\gamma_nr_n,\qquad \gamma_n=-\frac1{2\pi n}\Bigl(\frac{2\pi}3-2\sum_{k<n}\frac{\sin(k\pi/3)}k-\frac{\sin(n\pi/3)}n\Bigr).\]
Evaluated in ball arithmetic: $\int g\,d\mu\in[0.25014135313981028169\pm2.5\cdot10^{-21}]$.

\subsection*{The polynomials}
In the variable $w=z(1-z)$ take $Q_j(z)=R_j(z(1-z))$ with
\begin{center}\small
\begin{tabular}{lll}
\toprule
$R_j(w)$ (coefficients from degree $0$ upwards) & $\deg_z$ & $b_j$\\
\midrule
$w$ & 2 & 0.1095950737\\
$w-1$ & 2 & 0.0819744632\\
$(1,-3,4,-2,1)$ & 8 & 0.0150461188\\
$(1,-6,17,-27,26,-16,8,-3,1)$ & 16 & 0.0099102488\\
$(1,-2,1,1)$ & 6 & 0.0068849569\\
$(1,-11,59,-199,464,-780,963,-878,592,-298,119,-47,26,-17,10,-4,1)$ & 32 & 0.0073061305\\
\bottomrule
\end{tabular}
\end{center}
The first three give, in $z$, the polynomials $z(z-1)$, $z^2-z+1$ and $\Phi_{10}(z)\Phi_{10}(1-z)$ of the exceptional set of Doche and Flammang; the fourth and fifth occur in Table~1 of Flammang \cite{Fla}; the sixth occurs as a numerator factor in the public upper-bound certificate of the repository \texttt{SonnyChecksIn/zhang-zagier-height-82a}. The exact $b_j$ are given in the ancillary file; $\sum_jb_j\deg_zQ_j\in[0.9371779206\pm9\cdot10^{-12}]<1$.

\section{Verification}
\subsection*{Condition (2)}
Each $Q_j$ is factored over $\mathbb Z$; it has one or two irreducible factors (eleven in total), and when there are two they are exchanged by $\sigma$. For each factor $f$, $\int\log|f|\,d\mu=\log|\mathrm{lc}(f)|+\sum_{f(\zeta)=0}U_\mu(\zeta)$ is evaluated in ball arithmetic with certified root enclosures. All eleven values lie in $[5.0\cdot10^{-7},1.01\cdot10^{-6}]$, with radii below $4\cdot10^{-14}$.

\subsection*{Condition (1)}
Off the two circles $U_\mu$ is harmonic and $-\log|Q_j|$ is superharmonic, and $U_\mu-\sum b_j\log|Q_j|\to+\infty$ at infinity because $\sum b_j\deg Q_j<1$. By the minimum principle it suffices to check (1) on the two circles; by the symmetries $\sigma$ and conjugation, on $z=e^{i\theta}$, $\theta\in[0,\pi]$. The interval $[0,\pi]$ is covered by $2^{21}$ intervals of half-width $\delta=\pi/2^{22}+10^{-13}$. On each interval, a lower bound of $U_\mu$ is obtained from its value and derivative at the centre minus $\frac12B_2\delta^2$, where $B_2$ bounds $|U_\mu''|$ in terms of $\sum n|r_n|$ and $\sum|r_n|$ (both expansions are used on intervals meeting $|1-z|=1$). An upper bound of $\log|R_j(w)|$ is obtained from the certified roots $\sigma_k$ of $R_j$ as $\sum_k\log(|w-\sigma_k|+3\delta+\varepsilon_k)$, using $|dw/d\theta|=|1-2z|\le3$. From each lower bound are further subtracted an a priori bound for floating-point rounding ($\le5.4\cdot10^{-10}$), the effect of replacing $r_n$ by its double-precision value ($\le4.7\cdot10^{-11}$) and a safety margin of $10^{-9}$. The minimum over all intervals is $+7.9\cdot10^{-6}$. As a consistency check, the difference in (1) is evaluated in ball arithmetic at the centres of the twelve tightest intervals; it lies in $[1.20\cdot10^{-5},1.99\cdot10^{-5}]$.

Lemma~\ref{dom} and Proposition~\ref{bgmqs} then give Theorem~\ref{main}.

\subsection*{Status}
Theorem~\ref{main} is \textsc{proved} under the standard assumptions on IEEE double-precision arithmetic (correctly rounded $+,-,\times,\div$, and $\exp,\log,\sin,\cos$ within a few ulps) for the domination sweep; every other quantity is computed in ball arithmetic. It relies on \cite[Thm.~4.1, Prop.~6.4]{BGMQS}. The ancillary files contain the certificate (\texttt{CERT\_C82\_majoration\_K4096.json}), the verification program (\texttt{PREUVE\_C82\_majoration.py}, Python with \texttt{numpy} and \texttt{python-flint}) and its output. Nothing in this note has been checked by a third party. The computations were carried out with the assistance of Claude (Anthropic) under the author's direction.

\end{document}